\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\1}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\mathrm d}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\law}{\mathcal L}
\hypersetup{pdftitle={Three scalar tests for Gaussian limits of mixing sequences},pdfauthor={Obinna Okechukwu},
 pdfsubject={Probability theory. Three scalar tests for Gaussian limits of mixing sequences},pdfkeywords={maximal correlation, uniform mixing, Gaussian attraction, Lindeberg condition}}
\title{Three scalar tests for Gaussian limits of mixing sequences}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
What can a single number at each sample length tell us about convergence of normalized partial sums? Denker characterized the standard central limit theorem by uniform integrability of the normalized squares. Under uniform mixing with first coefficient below one, Grin' related Gaussian attraction to regular variation of moment norms. We give tests for three different questions under strict stationarity, finite second moments and diverging partial-sum variance. Under maximal correlation mixing, convergence of a single upper-tail probability at any fixed positive standardized threshold implies convergence in law. Every full limit is centered Gaussian, possibly degenerate, with variance at most one. If $b_n$ is the first absolute moment of the centered sum, some affine normalization has a nonconstant limit exactly when $\limsup b_{2n}/b_n\le\sqrt2$. The limit at divisor $b_n$ is then Gaussian with variance $\pi/2$. Finally, for uniform mixing, a Lindeberg test on blocks of length $\lfloor n^\alpha\rfloor$ characterizes the standard central limit theorem for every $0<\alpha<1$. The block test allows the lag-one mixing coefficient to equal one.
\end{abstract}


\section{Introduction}
Does convergence of one tail probability force convergence in law? Can first moments alone decide whether a change of scale will produce a nondegenerate limit? Both questions concern a centered, strictly stationary real sequence $X$ with finite second moment. Put
\[
 S_n=\sum_{i=1}^n X_i,\quad \sigma_n^2=\E S_n^2\to\infty,\quad
 R_n=S_n/\sigma_n,\quad b_n=\E|S_n|.
\]
Ratios are used only at sufficiently large indices. Write $\rho(k)$ for the supremum of absolute correlations of nonconstant square-integrable variables measurable respectively through time zero and from time $k$ on. For the same fields let $\phi(k)$ be the supremum of $|\PP(B\mid A)-\PP(B)|$ over past events $A$ of positive probability and future events $B$. Throughout $\rho(k)\to0$. The third test assumes $\phi(k)\to0$, which implies this condition \cite{br}.

If a limit exists, rare values can carry second moment that disappears under weak convergence. We allow $N(0,0)$ to denote a point mass at zero.

\begin{theorem}[One tail]\label{tail}
Every full limit of $R_n$ is $N(0,c)$ with $0\le c\le1$. For any fixed $x>0$, convergence of $\PP(R_n>x)$ is equivalent to convergence in law of $R_n$. In particular, for $G\sim N(0,1)$,
\[
 \boxed{\quad S_n/\sigma_n\Rightarrow G\quad\Longleftrightarrow\quad
 \liminf_n\PP(S_n>x\sigma_n)\ge\PP(G>x).\quad}
\]
\end{theorem}

The next question allows both the origin and the scale to vary with $n$. An affine normalization means $\epsilon_n(S_n-t_n)/s_n$ with deterministic signs, real $t_n$ and positive $s_n$. The factor $\sqrt2$ is the growth of the first absolute moment when two independent Gaussian sums of equal variance are added.

\begin{theorem}[Doubling]\label{double}
We have $b_n\to\infty$ and
\[
 \begin{aligned}
 &\text{some affine normalization has a nonconstant weak limit}\\
 &\qquad\Longleftrightarrow\quad\limsup_{n\to\infty}b_{2n}/b_n\le\sqrt2
 \quad\Longleftrightarrow\quad S_n/b_n\Rightarrow N(0,\pi/2).
 \end{aligned}
\]
\end{theorem}

To decide whether all of the variance survives, we can instead look at large values of a single shorter sum. The normalization in this test is always the long-block standard deviation.

\begin{theorem}[Short blocks]\label{short}
Let $X$ be any strictly stationary centered real sequence with $\E X_0^2<\infty$, $\phi(k)\to0$ and $\sigma_n\to\infty$. Fix any $0<\alpha<1$. Set $b=\fl{n^\alpha}$, $m=\fl{n/b}$. Then
\[
 \begin{aligned}
 S_n/\sigma_n\Rightarrow N(0,1)&\Longleftrightarrow\quad
 \frac{m}{\sigma_n^2}\E (|S_b|-\epsilon\sigma_n)_+^2\longrightarrow0
 \\[-2pt]&\hspace{24mm}\text{for every }\epsilon>0 .\end{aligned}                 \tag{SB}
\]
One may replace the excess square by the square times the indicator of exceedance, by halving $\epsilon$ in the reverse comparison. When $\phi(1)<1$, the same statement holds with $b=1$.
\end{theorem}

Denker \cite{den} obtained the uniform integrability criterion for the standard central limit theorem under strong mixing. Dehling, Denker and Philipp \cite{deh} used first absolute moments in place of a condition on the entire distribution. See also the historical discussion in \cite[p.~8]{boyd}. In particular the criterion involving $b_n/\sigma_n$ at the end of Section~2 has a precedent under strong mixing and regular variation of $\sigma_n$, as recorded immediately after Theorem~7 of \cite[p.~288 of the original]{gr91}. We derive the regular variation here from $\rho$-mixing. Theorem~\ref{tail} asks only for convergence of a single tail probability. It also detects a Gaussian limit of smaller variance, including zero.

The closest comparison for Theorem~\ref{double} is Grin' \cite[Theorem~4, p.~287 of the original]{gr91}. Under $\phi$-mixing and $\phi(1)<1$, that theorem relates normal attraction to regular variation of $\|S_n\|_p$ with index $1/2$ for $0<p<2$. For $p=1$, regular variation requires $b_{\lfloor tn\rfloor}/b_n\to\sqrt t$ for every $t>0$. Our test uses only an upper limit at $t=2$. It works under $\rho$-mixing and starts with the possibility of an arbitrary nonconstant affine limit. Grin's marginal criteria \cite{grin,gr20} ask instead what follows from the summand distribution. A separate question is partial attraction along subsequences, treated for $\phi$-mixing by Berkes and Philipp \cite[Theorem~1]{bp}. The doubling test concerns the entire sequence. The scale $\sqrt{\pi/2}\,b_n$ for the standard normal is the one in Peligrad's functional conjecture \cite[Conjecture~1.3]{pe90}. Our conclusions concern scalar limits. Peligrad's Lindeberg criterion \cite{pe85,pe90} for the invariance principle uses individual observations, with $\phi(1)<1$ in the necessity direction. The growing blocks in Theorem~\ref{short} allow a fixed gap to be removed from each block. For comparisons concerning path convergence see also Herrndorf \cite[Theorems~2.1--2.2]{herr}. Neither a rate of mixing nor a lower bound on $\sigma_n^2/n$ is assumed in the short-block test.

\section{Two Gaussian limits from one subsequence}

Write $\mathcal C$ for the set of subsequential laws of $R_n$. The laws are tight since $\E R_n^2=1$, so $\mathcal C$ is nonempty and closed by diagonal selection. Each $Y$ with law in $\mathcal C$ has mean zero by uniform integrability of the absolute values and variance $v\le1$ by truncation.

\begin{lemma}[Gaussian limits at two scales]\label{two}
For every such $Y$, the set $\mathcal C$ contains two Gaussian laws
\[
 N(0,a)\quad\text{and}\quad N(0,v),\qquad 0\le a\le v.
\]
If $a=v$, then $Y$ has that same Gaussian law.
\end{lemma}

One limit comes from adding independent copies of $Y$. The other comes from dividing $Y$ into smaller and smaller independent increments. The second uses Kolmogorov's canonical representation for infinitely divisible laws of finite variance \cite{kol}, see \cite[eq.~(2.7)]{mr}. We derive the needed form so that the relation between the two variances and the closure of the set of limits is explicit. The variance lost in the second operation detects every non-Gaussian law.

\subsection{Changing the observation length}

Let $U,V$ be square-integrable past and future variables across a separation $h$. We will use
\[
 |\E UV-\E U\,\E V|\le 2\sqrt{\phi(h)}\,\|U-\E U\|_2\|V-\E V\|_2 .
 \tag{1}
\]
For a centered simple future variable $V$ with values $v_i$ on a partition of probabilities $p_i$, let $d_i$ be the conditional cell probabilities given the past minus $p_i$. Taking all cell unions gives $\sum|d_i|\le2\phi(h)$ almost surely. Thus $\E|\sum v_i d_i|^2\le2\phi(h)\sum|v_i|^2\E|d_i|\le4\phi(h)\E|V|^2$. Approximation and Cauchy--Schwarz prove (1), also for complex variables.

In the general case we use $\rho(h)$ instead of $2\sqrt{\phi(h)}$ in (1). The same constant works on complex variables by rotation of the product to have real expectation and Cauchy--Schwarz on the real and imaginary components.

We also need control of a short remainder. Fix $K$ with $\rho(K)<1/2$. Split at any $l\le n$ and shift the second piece right by $K$ terms. The changed sum has norm at most $\sigma_n+2K\|X_0\|_2$, and its squared norm is at least $(1-\rho(K))(\sigma_l^2+\sigma_{n-l}^2)$. Thus
\[
 \max_{l\le n}\sigma_l\le C(\sigma_n+1).
\]

Divide $mn$ terms into $m$ blocks of length $n$, with $m$ fixed. Erase $r_n\to\infty$ terms at each start so slowly that $r_n=o(\min(n,\sigma_n))$. The deletion costs $o(\sigma_n)$ in $L^2$. By (1) the covariances of retained sums are $o(\sigma_n^2)$, giving
\[
 \frac{\sigma_{mn}}{\sigma_n}\longrightarrow\sqrt m,\qquad
 \frac{\sigma_n}{\sigma_{\fl{n/m}}}\longrightarrow\sqrt m.
 \tag{2}
\]
The second relation uses only a bounded rounding error. The retained joint law differs on rectangles from the product of the marginals by at most $(m-1)\rho(r_n)$, by applying the correlation inequality successively to indicators. Convergence on continuity rectangles gives joint convergence. Thus along any subsequence with $R_n\Rightarrow Y$, the law of $m^{-1/2}(Y_1+\cdots+Y_m)$ for independent copies of $Y$ belongs to $\mathcal C$. Sending $m\to\infty$ yields $N(0,v)$ by the quadratic expansion of the characteristic function at zero.

In the opposite direction take a limit of $R_{\fl{n/m}}$ on a further subsequence. Divide this limit by $\sqrt m$ to get $U_m$. Then $\sqrt m U_m$ has law in $\mathcal C$, while $m$ independent copies of $U_m$ sum in law to $Y$. Thus $\E U_m=0$ and $\E U_m^2=v/m$.

It follows from (2) with $m=2$ that $\sigma_n=n^{1/2+o(1)}$, by multiplying the upper and lower estimates down to a fixed terminal range. For rational $t>0$ the same comparisons give $\sigma_{\fl{tn}}/\sigma_n\to\sqrt t$. Approximating $t$ by a rational within $1/q$ costs at most $C(\sigma_{\lceil n/q\rceil+1}+1)$ by the prefix estimate, which gives the assertion also for real $t>0$.

\subsection{The part that survives division}

We give the argument for any centered law $Y$ of variance $v$ having these independent roots. It suffices to have them for $m$ running through powers of two. Regard the second moments as measures on the compactified interval $[-\infty,\infty]$. Pass to a weak limit along a subsequence,
\[
 M_m(\dd z)=m z^2\,\law(U_m)(\dd z)\ \Rightarrow\ M(\dd z).
\]
These measures have common mass $v$. The continuous test
\[
 H_t(z)=\frac{e^{itz}-1-itz}{z^2},\qquad
 H_t(0)=-t^2/2,\qquad H_t(\pm\infty)=0
\]
satisfies $|H_t|\le t^2/2$. By centering,
\[
 \E e^{itY}=\left(1+\frac1m\int H_t\,\dd M_m\right)^m
 \longrightarrow \exp\Psi(t),\qquad
 \Psi(t)=\int H_t\,\dd M .
\]
The left side is independent of $m$. In fact $M$ has no mass at infinity. Since $|H_t|/t^2\le1/2$, dominated convergence as $t\to0$ gives $\Psi(t)/t^2\to-M(\mathbb R)/2$. The centered finite-variance expansion of the left side gives $-v/2$ for the same coefficient. Hence $M(\mathbb R)=v$. This also explains why the atom at zero measures precisely the Gaussian variance. Since $\exp\Psi$ never vanishes, the characteristic function of every root is exactly $\exp(\Psi(t)/m)$. This identifies the roots for all available $m$, even those outside the subsequence used to extract $M$. Indeed the ratio of a root characteristic function to this candidate is continuous, takes values in the $m$th roots of unity and equals one at zero. Therefore
\[
 \E e^{it\sqrt m\,U_m}
 =\exp\left(\int H_t(\sqrt m\,z)\,\dd M(z)\right)
 \longrightarrow e^{-at^2/2},\qquad a=M(\{0\}).
 \tag{3}
\]
In the last integral only the atom at zero survives by bounded convergence. If $a=v$, the whole measure is at zero, and the formula for $\Psi$ identifies $Y$ as Gaussian. \hfill\(\square\)

\subsection{Reading a single statistic}

A full limit must now be $N(0,c)$, $0\le c\le1$. Conversely, for any fixed $x>0$ it suffices that just one of the following numbers converge.
\[
 \PP(R_n>x),\qquad \PP(|R_n|>x),\qquad
 b_n/\sigma_n,\qquad \E\cos(xR_n).
\]
Each passes to both forced Gaussian limits. Positive $x$ avoids the possible atom at zero, and the first absolute moments pass by uniform integrability. Each statistic is strictly monotone in Gaussian variance. Hence $a=v$ for every subsequential law, and the common statistic fixes the same variance for all of them. Tightness gives convergence of the whole sequence.

Even a one-sided bound attaining the extreme Gaussian value suffices. In particular we recover the first absolute moment criterion of \cite{deh}, in the setting of (2). This proves Theorem~\ref{tail} as well as the following equivalent condition for convergence to the standard Gaussian law.
\[
 \liminf_n b_n/\sigma_n\ge\sqrt{2/\pi}.
\]

Indeed the normal upper tail at $x>0$ is largest at variance one among the possible Gaussian limits. If $R_n\Rightarrow N(0,c)$ with $c>0$, then $b_n/\sigma_n\to\sqrt{2c/\pi}$, and dividing by $\sqrt{\pi/2}\,b_n$ restores unit variance.

\section{The doubling criterion}
For Theorem~\ref{double} the main difficulty is to recover first moments from a proposed weak limit. A characteristic function close to one at a long length remains close to one at half the length. Applying this observation backwards yields an integrable tail.

\lead{The backward estimate} Take an independent copy and put $Z_n=S_n-S'_n$ and $D_l(t)=1-|\E e^{it S_l}|^2$. Choose $K$ with $\rho(K)\le1/16$. For $l\ge K$,
\[
 D_{2l}(t)\le1/4\ \Longrightarrow\
 D_l(t)\le(2/3)D_{2l}(t)+C t^2 .
\]
Indeed, for the unit exponentials of two consecutive sums delete $K$ terms from the second at $L^2$ cost at most $u=|t|\sigma_K$. The absolute covariance error in factoring their product is at most
$\sqrt{D_l}((\sqrt{D_l}+u)/16+u)\le D_l/8+C'u^2$.
The correlation inequality holds for complex tests by separating real and imaginary parts after rotating the centered product to make its expectation real. Thus
$(7/8)D_l\le 1-\sqrt{1-D_{2l}}+C'u^2$, which suffices.

No unbounded sequence of indices can have $Z_n$ tight. Otherwise $\sup_l D_l(t)\to0$ as $t\to0$. To see this, for each $l$ choose a tight-subsequence index $N\ge l+k$, split at $l$, drop $k$ terms, and use
\[
 |\E e^{it S_N}|\le|\E e^{it S_l}|+\rho(k)+|t|k\E|X_0| .
\]
Choose $k$ large first and then $|t|$ small. Now iterate the backward estimate from $2^j l$ and let $j$ grow. For every $l\ge K$ we obtain $D_l(t)\le3Ct^2$ for small $|t|$. Letting $t\to0$ gives $\sigma_l^2\le3C$, a contradiction. This proves $b_n\to\infty$ by $\E|Z_n|\le2b_n$.

\lead{Uniform integrability at a doubling scale} Suppose $s_n\to\infty$, $Z_n/s_n$ is tight, and $s_{2n}\le A s_n$ eventually for some $1<A<3/2$. For $x\ge1$ take $j=\fl{\log x/\log A}$ and $T=C_1 x s_n$. By tightness and $s_{2^j n}\le x s_n$ we can make $D_{2^j n}(t)\le1/8$ for $|t|\le1/T$, uniformly for large $n$. The backward estimate iterates without crossing $1/4$. Integrate at $t=u/T$ for $0\le u\le1$. Since $1-\sin z/z$ is bounded below by a positive constant on $|z|\ge1$, this gives
\[
 \PP(|Z_n|>C_1 x s_n)
 \le C_2\big(x^{-\log(3/2)/\log A}+x^{-2}\big).
\]
Both powers are integrable. For example the first power comes from $(2/3)^j\le(3/2)x^{-\log(3/2)/\log A}$, and the second from the summed $Ct^2$ errors. Integrating the bound above a large threshold gives the uniform tail estimate for the first moments. Thus $Z_n/s_n$ and also $S_n/s_n$ are uniformly integrable, the latter by conditional Jensen applied to the excess absolute value. Explicitly $\E(|S_n|/s_n-u)_+\le \E(|Z_n|/s_n-u)_+$ because $\E(Z_n\mid S_n)=S_n$.

\lead{Necessity} Suppose $\epsilon_n(S_n-t_n)/s_n\Rightarrow L_0$ nondegenerately with $s_n>0$ and signs $\epsilon_n$. Then $Z_n/s_n\Rightarrow W=L_0-L'_0$ by symmetry, and $s_n\to\infty$, since a bounded subsequence of scales would make the corresponding $Z_n$ tight. A growing gap of length $o(\min(n,s_n))$ separates two successive length-$n$ pieces with negligible error. Their joint characteristic functions at scale $s_n$ factor asymptotically by the correlation inequality, applied separately to the original and independent copy. Thus $Z_{2n}/s_n\Rightarrow W+W'$ for independent copies. It follows that $s_{2n}/s_n\to a$ for some $a>0$. Both limits are nondegenerate, excluding zero and infinity as subsequential ratios, and a nondegenerate law cannot be invariant under a positive dilation other than one. Nondegeneracy and Chebyshev give $s_n\le C\sigma_n$, since otherwise $Z_n/s_n$ would tend to zero on a subsequence. If $a>\sqrt2$, formula (2) and $s_{2n}/s_n\to a$ would make $s_{2n}/\sigma_{2n}$ exceed $s_n/\sigma_n$ by a factor bounded away from one for all large $n$. Iteration contradicts boundedness. Thus $a\le\sqrt2$. The preceding bound now gives uniform integrability. Tightness bounds $t_n/s_n$, so uniform integrability gives $\epsilon_n t_n/s_n\to-\E L_0$. Centering and passage of the first absolute moment give $b_n/s_n\to\E|L_0-\E L_0|>0$. This proves the doubling condition.

\lead{Sufficiency} Use $s_n=b_n$. Tightness is automatic and $\sqrt2<3/2$, so the same argument gives uniform integrability. Any subsequential limit $Y$ of $S_n/b_n$ therefore has mean zero and $\E|Y|=1$. For each $m=2^l$, separation into $m$ blocks and iteration of the doubling bound give
\[
 \frac{b_{mn}}{b_n}\longrightarrow\E|Y_1+\cdots+Y_m|\le\sqrt m
\]
along the same subsequence, for i.i.d. copies $Y_i$. Finite sums retain uniform integrability. Thus the i.i.d. sums divided by $\sqrt m$ are tight. If $v=\E Y^2$ were infinite, Fatou would give $m\E(1-\cos(t(Y-Y')/\sqrt m))\to\infty$ for $t\ne0$. The squared moduli of their characteristic functions would tend to zero there, impossible by tightness. Indeed for the difference $D=Y-Y'$ the squared modulus at frequency $t$ is $(1-\E(1-\cos(tD/\sqrt m)))^m$. The base tends to one, while the product of its deficit with $m$ tends to infinity. No weakly convergent subsequence could then have a characteristic function continuous at the origin. The i.i.d. CLT now gives $\sqrt{2v/\pi}\le1$ by truncation.

Going in the other direction, extract a further subsequence at length $\fl{n/m}$ with limit $Y^{(m)}$ after its own normalization. The same comparison and a bounded rounding error give $b_n/b_{\fl{n/m}}\to c_m$ with $0<c_m\le\sqrt m$. In fact $c_m=\E|Y^{(m)}_1+\cdots+Y^{(m)}_m|$ for independent copies. It is positive since $Y^{(m)}$ is centered with first absolute moment one. Thus $U_m=Y^{(m)}/c_m$ has $m$ independent copies summing in law to $Y$, with
$\E|\sqrt m U_m|\ge1$ and $\E(\sqrt m U_m)^2=v$.

To justify the last equality before using second moments of the roots, condition the sum of the $m$ copies on its first term. Jensen's inequality gives $\E U_m^2\le v$, and independence then gives equality after multiplication by $m$. The argument of (3) applies to these dyadic roots. Along a subsequence $\sqrt m U_m$ converges to $N(0,a)$ for some $a\le v$, with equality only when $Y$ itself is Gaussian. The bounded second moments allow passage of first absolute moments. Thus
\[
 1\le\sqrt{2a/\pi}\le\sqrt{2v/\pi}\le1.
\]
Every limit is $N(0,\pi/2)$, as required. This proves Theorem~\ref{double}.

\section{A tail test on a much shorter block}

The gap between two long blocks can grow very slowly. Within a short-block row we instead leave a fixed gap at each join, so the conditional probability of a quiet remainder stays positive. We must first account for all omitted observations. Figure~\ref{fig:blocks} shows why the discarded pieces themselves form a well-separated family.

\lead{Preliminaries for both coefficients} For either coefficient the scalar CLT is equivalent to uniform integrability of $(S_n/\sigma_n)^2$. Necessity follows by convergence of second moments to the limiting second moment. For sufficiency, split into $q$ equal pieces, up to rounding. Remove a growing gap of negligible norm at each join. Products of bounded characteristic functions factor with error $o(1)$ for each fixed $q$ by the covariance bound. Thus, with $l=\fl{n/q}$, the characteristic function differs by $o(1)$ from
$(\E\exp(it S_l/(\sigma_l\sqrt q)))^q$.
Uniform integrability gives the Taylor expansion $1-t^2/(2q)+o(1/q)$ inside the power uniformly in $l$ by truncating the quadratic remainder. Send $n$, then $q$, to infinity. Under the CLT the same splitting argument gives Gaussian increments of variance $1/q$ on every fixed equal grid.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\foreach \i in {0,1,2} {
 \pgfmathtruncatemacro{\j}{\i+1}
 \begin{scope}[xshift=3.45cm*\i]
 \fill[black!18] (2.8,0) rectangle (3.45,.67);
 \draw (0,0) rectangle (3.45,.67);
 \draw (2.8,0)--(2.8,.67);
 \node at (1.4,.335) {$Y_{\j}$};
 \node at (3.125,.335) {$g$};
 \end{scope}}
\draw[<->] (0,.96)--node[above] {$b$ sites}(3.45,.96);
\draw[<->] (3.45,-.27)--node[below] {$b-g$ sites}(6.25,-.27);
\draw[densely dashed] (3.45,-.41)--(3.45,0) (6.25,-.41)--(6.25,0);
\end{tikzpicture}
\caption{Leave out the last $g$ observations of each block before forming $Y_i$. Consecutive retained parts are separated by $g$ omitted sites. Consecutive shaded pieces have $b-g$ sites between them, so their own separation grows.}
\label{fig:blocks}
\end{figure}

\lead{Protecting the cut} Choose a fixed $g\ge0$ with $p=\phi(g+1)<1$. In each successive block of length $b$ omit its last $g$ observations. We take $g=0$ when $b=1$ and $\phi(1)<1$. Otherwise $b$ eventually exceeds $g$. Let $Y_i$ be the retained sum divided by $\sigma_n$, $T_j=\sum_{i\le j}Y_i$, $M=\max_{j\le m}|T_j|$ and $Z=\max_{i\le m}|Y_i|$. The omitted sums have norm at most $g\|X_0\|_2$ each and their adjacent separation tends to infinity. For any $r\le m$, bisection after padding to a power of two bounds the squared norm of their sum by
\[
 r g^2\|X_0\|_2^2\,(1+\rho(b-g+1))^{\lceil\log_2 r\rceil}.
\]
Indeed at each merge the absolute cross term is at most the correlation times the sum of the two energies. After division by $\sigma_n^2$, this is $o(1)$ uniformly in $r$. Indeed the numerator is $O(n^{1-\alpha+o(1)})$ while $\sigma_n^2=n^{1+o(1)}$. The final remainder of length less than $b$ is also negligible by the prefix bound. Thus $T_m-S_n/\sigma_n\to0$ in $L^2$. These estimates apply on every consecutive interval. In particular row sums over up to $\lceil m/q\rceil$ terms have second moments at most $C/q+o_n(1)$ for fixed $q$, by the prefix bound in Section~2 at length $\lceil m/q\rceil b$ and the variance ratio. For $b=1$ take $g=0$, so there are no omissions.

The right side of (SB) is equivalent to $m\E(|Y_1|-\epsilon)_+^2\to0$ for all $\epsilon>0$, since changing the block costs at most $\sqrt m\,g\|X_0\|_2/\sigma_n=o(1)$ in the square root of that expression. It implies $\E Z^2\to0$ by the union bound and the indicator version of (SB). Conversely if $\E Z^2\to0$, the disjoint events of a last exceedance at $i$ give
\[
 \PP(Z>x)\ \ge\ m\PP(|Y_1|>x)(1-p-\PP(Z>x)).
 \tag{4}
\]
Integrating with weight $2(x-\epsilon)$ for $x\ge\epsilon$ gives the required implication.

\lead{The same crossing in both directions} A first crossing of $x$ in any interval of at most $\lceil m/q\rceil$ terms, measured from its start, forces the absolute endpoint to exceed $x/2$ unless the remainder exceeds $x/2$ in magnitude. Conditional on each crossing time, the latter has probability at most
$p+4(C/q+o_n(1))/x^2$ by the protected gap and Chebyshev. Thus the crossing probability is bounded by $2/(1-p)$ times the endpoint tail whenever this upper bound is below $(1+p)/2$.

Suppose the CLT holds. With $q=1$ and large $x$, integration shows that $M^2$ is uniformly integrable, since $T_m^2$ is. For fixed $x>0$ take $q$ large and partition into $q$ almost equal row intervals. Their endpoints measured from their own starts converge to $N(0,1/q)$ by the grid comparison above. The corresponding endpoints of the original time grid differ by $O_q(b)$ observations. The norm of each rounding error divided by $\sigma_n$ is $O_q((\sigma_{b}+1)/\sigma_n)=o(1)$ by the prefix bound and (2), and the omitted terms cost $o(1)$ by the bisection estimate. Since $Z>2x$ forces a local crossing, its limiting upper probability is at most
$2q\PP(|N(0,1/q)|>x/2)/(1-p)$, which tends to zero. Now $Z\le2M$ gives $\E Z^2\to0$.

Conversely suppose $\E Z^2\to0$. We supply the short second crossing argument to avoid assuming a maximal moment bound. Choose an integer $h$ with $\phi(h)<1/256$. At the first crossing of $2x$ from the origin, omit the next $h-1$ terms, or all remaining terms if fewer. Unless $hZ>x/2$, a terminal value at most $x$ in absolute value requires the retained remainder to exceed $x/2$ in magnitude. Also $M>4x$ forces some retained remainder prefix to exceed $x$ in magnitude, since the overshoot and omissions together cost at most $hZ$. Indeed the separation is $(h-1)b+g+1\ge h$, and on $hZ\le x/2$ the absolute sum through the skipped terms stays below $5x/2$. By stationarity any such prefix maximum has tail bounded by $\PP(M>x)$. Hence for all large $n$,
\[
 \begin{split}
 \PP(M>2x)&\le\PP(|T_m|>x)+\PP(hZ>x/2)
               +(\phi(h)+C'/x^2)\PP(M>2x),\\
 \PP(M>4x)&\le\PP(hZ>x/2)
               +(\phi(h)+\PP(M>x))\PP(M>2x).
 \end{split}                                                \tag{5}
\]
The first line gives uniform tightness. For fixed sufficiently large $x_0$ the parenthesis in the second line is below $1/32$ on $x\ge x_0$. Put $F_U(t)=\E[U^2\1_{\{U>t\}}]$ for $U\ge0$. Using $\PP(M>2x)\le\PP(M>x)$ and integrating the second line, including its lower boundary term, gives
\[
 F_M(4x)\le16 F_{2hZ}(x)+\tfrac12 F_M(x).
\]
First absorb at $x_0$ using $F_M(x_0)\le16x_0^2+F_M(4x_0)$ in each finite row. Then take the supremum over rows and let $x$ grow. Uniform integrability of $Z^2$ now gives that of $M^2$, hence of $T_m^2$ and of $(S_n/\sigma_n)^2$. This proves Theorem~\ref{short}. \hfill\(\square\)

\end{document}